\documentclass[11pt]{article}
\usepackage[letterpaper,margin=0.85in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,txfonts,microtype,xcolor,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={The inverse-square critical jump and field inequalities for random clusters below weight two},pdfauthor={Mark Gladden}}
\definecolor{deepblue}{HTML}{185A7A}
\definecolor{warm}{HTML}{A2461B}
\definecolor{teal}{HTML}{16786C}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}
\newcommand{\conn}{\longleftrightarrow}
\newcommand{\miss}{\not\longleftrightarrow}
\newcommand{\fr}{\mathrm f}
\newcommand{\wi}{\mathrm w}
\newcommand{\FK}{\phi}

\newcommand{\mass}{\mathcal B}

\newcommand{\TV}{\operatorname{TV}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\title{The inverse-square critical jump and field inequalities\\for random clusters below weight two}
\author{Mark Gladden - Astra 6.3\\\small\href{https://eqp.ai}{EQP.ai} research laboratory}
\date{}
\begin{document}
\maketitle
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}
\begin{abstract}
Consider the random-cluster model on the line with $1<q<2$ and bond weights $e^{\lambda J_n}-1$ at distance $n$, for nonnegative summable $J$. If $n^2J_n\to B\in(0,\infty)$, the critical density satisfies $\lambda_c B\theta_c^2=1$ for both free and wired boundaries. We give two-sided bounds for oscillating tails with $\liminf n^2J_n>0$ and $\liminf_{N\to\infty}\sum_{j\ge1}\min(j,N)J_j/\log N<\infty$. If $n^2J_n\to\infty$ and Pei's proportion condition holds, the critical density is zero. A radial inequality for the transformed ghost connection probability on finite graphs yields equality of free and wired laws at every strength for summable translation-invariant interactions of connected infinite support on $\Z^d$. On countable networks with summable incident rates the optimal universal lower factor comparing free to wired percolation probabilities is $2-q$. A comparison for sets controls the pressure loss under small deletions. At a possible interface, conditioning turns the remaining crossing bonds into a single parallel family and preserves the full exponent in the crossing estimate.
\end{abstract}

\section{Critical density and boundary conditions}\label{sec:intro}
How much of an infinite cluster is already visible inside a large free interval at the transition? This question matters for the inverse-square interaction because the total rate of bonds crossing a cut grows only logarithmically with the observation scale. A cluster of density $\theta$ on either side presents a fraction close to $\theta^2$ of the pairs. To compare the cost of closing them with the number of possible cuts, one needs the coefficient of the logarithm.

Fix a real cluster weight $q\ge1$. A bond of rate $K_e\ge0$ has weight $w_e=e^{K_e}-1$. On a finite graph the Fortuin--Kasteleyn (FK) law assigns mass proportional to
\[
 q^{k(A)}\prod_{e\in A}w_e
\]
to the open edge set $A$, counting isolated vertices among its $k(A)$ components. Wiring a set identifies its vertices. On an infinite network let $\FK^\fr_K,\FK^\wi_K$ denote the free and wired limits, respectively, obtained by omitting the exterior or identifying it to one vertex. All rates are finite, and the incident rates at each vertex are summable.

On $\Z$ take $K_{\{i,j\}}=\lambda J_{|i-j|}$ with $J_n\ge0$, $\sum_{n\ge1}J_n<\infty$. Put
\begin{equation}\label{eq:tails}
 B_-=\liminf_{n\to\infty} n^2J_n,\qquad
 \mass_J(N)=\sum_{n\ge1}\min(n,N)J_n,\qquad
 C_-=\liminf_{N\to\infty}\frac{\mass_J(N)}{\log N}.
\end{equation}
The middle quantity counts the coupling of $N$ consecutive points to the half-line on their right. Comparing with $b/n^2$ for $b<B_-$ gives $B_-\le C_-$. Write $\theta^i(\lambda)=\FK^i_{\lambda J}(0\conn\infty)$, $i=\fr,\wi$, and let $\lambda_c=\inf\{\lambda\ge0:\theta^\wi(\lambda)>0\}$.

\begin{theorem}[The critical product]\label{thm:jump}
Suppose $1<q<2$, $B_->0$ and $C_-<\infty$. The two boundary laws agree at every finite strength, $0<\lambda_c<\infty$, and their common density $\theta$ jumps from zero to $\theta_c=\theta(\lambda_c)>0$, with
\begin{equation}\label{eq:sandwich}
 \lambda_c B_-\theta_c^2\ \le\ 1\ \le\ \lambda_c C_-\theta_c^2 .
\end{equation}
In particular, if $B_-=C_-=B$, then $\lambda_c B\theta_c^2=1$. This applies whenever $n^2J_n\to B\in(0,\infty)$.
\end{theorem}

The identity can hold even when $n^2J_n$ is unbounded. For example, take
\[
 J_n=B/n^2+n^{-3/2}\ind_{\mathcal P}(n),
 \qquad \mathcal P=\{2^k:k=0,1,2,\ldots\},\qquad B>0 .
\]
The extra terms contribute at most $\sum_{k\ge0}2^{-k/2}$ to $\mass_J(N)$ uniformly in $N$, and $n^2J_n=B$ off the powers of two. Thus $B_-=C_-=B$.

The jump phenomenon goes back to Aizenman and Newman \cite{an} and Aizenman, Chayes, Chayes and Newman \cite{accn}. Wang, Li, Chen and Yao \cite[Supplement VIII, (S46)--(S47)]{wang} characterize existence of the transition by $C_->0$. Pei \cite[Theorem 1.1 and Corollary 1.2]{gap} proves the right inequality in \eqref{eq:sandwich} for the wired density for every $q\ge1$. Pei's comparison on networks \cite[Theorem 1]{network} then gives positivity of the free density for $q<2$. Our contribution to \eqref{eq:sandwich} is the left inequality for fractional $q$ together with equality of the boundary laws. Appendix~\ref{sec:cap} gives a separate lower bound for the density of a stationary ergodic bond law under a pointwise bound on its conditional opening probabilities.

For inverse-square asymptotics the endpoint identities are due to Pei \cite[Theorem 1.1]{inv} for independent bonds and Bhattacharya \cite[Theorem S1.1]{bh} for Ising spins, where $\lambda=2\beta$. As Pei explains in \cite[Remark 7.3]{inv}, independence enters at two places in the percolation proof. First, what happens to the pressure when a layer of weak bonds is removed? Second, after exposing the internal clusters on opposite sides of a cut, what is the cost of keeping them apart? We answer the first question by comparing a ghost field with independent marks. For the second, we retain a condition on the \emph{full} clusters at the cut. It lets us pay a single factor $q$ for all the unexposed bonds.

\subsection{The field inequality and its consequences}
On a finite graph $G=(V,E)$ add a vertex $g$, the ghost, with a bond of rate $H_i$ to each $i\in V$. Write $\Prb_H$ for the resulting free law, $m_s(H)=\Prb_H(s\conn g)$ and $\E_0$ for zero-field expectation. All field coordinates are finite and nonnegative unless specified otherwise. For a vertex set $A$ let $H_A=\sum_{i\in A}H_i$. Put
\[
 r=q-1,\qquad \delta=2-q,\qquad L(u)=\log\frac{1+ru}{1-u},\qquad R(u)=e^{-L(u)}.
\]

\begin{theorem}[Radial field inequality]\label{thm:ray}
For $1\le q\le2$, every finite graph, every $s\in V$ and $0<c<1$,
\begin{equation}\label{eq:radial}
 L(m_s(cH))\ \ge\ cL(m_s(H)).
\end{equation}
In particular $m_s(cH)>c\,m_s(H)$ whenever $m_s(H)>0$.
\end{theorem}

Indeed $L(0)=0$ and $L''(u)=(1-u)^{-2}-r^2(1+ru)^{-2}>0$ for $0<u<1$. We compare every point on a ray with the origin and a larger field. We leave open full concavity along rays for general fractional weights.

Let $C_s$ be the ordinary cluster of $s$ at zero field and $C(S)=\bigcup_{s\in S}C_s$. Write $S\miss g$ when no vertex of $S$ connects to $g$. Denote by $\FK^T$ the law with $T$ wired, and by $\FK^\fr$ the free law, both on the ordinary graph.

\begin{theorem}[Wiring and marks]\label{thm:wire}
For $1<q<2$ put $d_*=\delta/q$. For all finite graphs,
\begin{align}
 \E_0 e^{-d_*H_{C_s}}&\le R(m_s(H))^{d_*},\label{eq:singleton}\\
 \E_0 e^{-(d_*/q)H_{C(S)}}&\le \Prb_H(S\miss g)^{d_*^2}.\label{eq:set}
\end{align}
Consequently, for every vertex $s$ and target set $T$,
\begin{equation}\label{eq:sharp}
 \FK^\fr(s\conn T)\ \ge\ (2-q)\,\FK^T(s\conn T).
\end{equation}
On any countable network with summable rates at each vertex,
$\FK^\fr_K(s\conn\infty)\ge(2-q)\FK^\wi_K(s\conn\infty)$.
The factor $2-q$ is optimal in both hitting comparisons.
\end{theorem}

The two estimates have different purposes. The first captures the sharp linear factor, whose upper obstruction is Pei's regular-tree example \cite[Proposition 3(i)]{network}. The second controls the probability that \emph{every} cluster seen by a test set misses the ghost. It applies even when individual hit probabilities stay well below one. We make no optimality claim for its exponent.

\begin{theorem}[Lattice boundary laws]\label{thm:lattice}
Let $1<q\le2$ and let $K$ be a nonnegative symmetric summable translation-invariant interaction on $\Z^d$, $d\ge1$. At a uniform field $h>0$ the free and wired laws with ghost agree. At zero field they agree if the set of positive displacements is infinite and generates $\Z^d$ as a group. This applies to every positive finite multiple of such an interaction.
\end{theorem}

At $q=2$, Raoufi \cite[Corollary 3]{raoufi} gives zero-field equality even for finite generating support. For $1<q<2$, Pei \cite[Corollary 2]{network} gives agreement when the free density vanishes. The issue here is equality when there is percolation, including at exceptional strengths where differentiability of the pressure cannot be assumed. Theorems~\ref{thm:ray} and~\ref{thm:lattice} are proved in Sections~\ref{sec:radial} and~\ref{sec:lattice}. Section~\ref{sec:marks} proves Theorem~\ref{thm:wire} and explains the relation to Wu and Yang's separation argument \cite{wy}.

\subsection{Beyond the inverse square}
Let $b_N^\epsilon$ be the $\lceil\epsilon N\rceil$-th largest entry of $J_1,\ldots,J_N$. The following consequence uses the pressure bound in Section~\ref{sec:pressure} and Pei's reduction \cite[\S7]{heavy}.

\begin{theorem}[Heavier tails]\label{thm:heavy}
For $1<q<2$ suppose
\begin{equation}\label{eq:heavy}
 n^2J_n\longrightarrow\infty,\qquad
 \inf_{0<\epsilon<1}\liminf_{k\to\infty}
 \frac{\mass_J(2^k)}{\epsilon\sum_{j=0}^k4^j b_{2^j}^\epsilon}=0 .
\end{equation}
Then $0<\lambda_c<\infty$, and both boundary laws have zero infinite-cluster density at $\lambda_c$. In particular the density is continuous there.
\end{theorem}

The two requirements in \eqref{eq:heavy} are separate. For example, $J_n=n^{-2}$ satisfies the second since the ratio tends to a quantity of order $\epsilon$ for small $\epsilon$. The first permits arbitrarily strong connections between dense blocks. Subject to the first requirement, the second holds if eventually $J_n\le f_n$, $J_n\ge c f_n$ on a set of positive lower density, and $0<f_v\le C(u/v)^s f_u$ for all large $v\ge u$, for some $c,C>0$ and $s>1$ \cite[\S6]{heavy}. This includes $J_n=n^{-2}\log\log n$ for large $n$. For the power lower bound $J_n\ge c n^{-s}$ eventually with $1<s<2$, critical nonpercolation already follows from Pei \cite[Theorem 5]{network}, building on Berger's argument. The logarithmic example lies outside that power range. In Section~\ref{sec:finish} we give the deduction for both hypotheses in \eqref{eq:heavy}.

\section{Two field scales on a finite graph}\label{sec:radial}
We use standard FK comparison and positive association for $q\ge1$ \cite[Chapters 1--4]{grimmett}. Conditional on the other bonds, an edge of weight $w$ opens with probability $w/(1+w)$ if the endpoints are already connected, and $w/(q+w)$ otherwise. Parallel rates add. After summing the field edges and removing the constant $q$ for the ghost, an ordinary component $C$ contributes
\[
 q+e^{H_C}-1=e^{H_C}+r .
\]
It hits $g$ with conditional probability $(e^{H_C}-1)/(e^{H_C}+r)=L^{-1}(H_C)$, independently across ordinary components. See Hansen and Klausen \cite[Lemma 2.13 and the preceding definition]{hk} for the uniform-field formula and the transform $L/2$. We write $P_H$ for the ordinary edge marginal of $\Prb_H$. It changes with the field.

\paragraph{Known cases and range.}
At $q=1$, $R(m_s(H))=\E_0 e^{-H_{C_s}}$, so Jensen's inequality suffices. At $q=2$, Ding, Song and Sun \cite[Theorem 1.1, (1.3)]{dss} imply even ray concavity of $F(t)=L(m_s(tH))/2$. Indeed, for Ising couplings $K_e/2$ this is $\operatorname{arctanh}\langle\sigma_s\rangle_{tH/2}$ by conditioning the spin of the ghost to be positive. A field shift at $s$ adds that shift to the inverse hyperbolic tangent by the two spin odds. For $x,y\ge0$ use in their inequality the increment $h=(x+y)H/4$ and background
$g_0=(x-y)H/4+(F(y)-F(x))\ind_s/2$.
By spin reversal the magnetizations at $g_0\pm h$ are $\pm\tanh((F(x)+F(y))/2)$. Their difference is bounded by $2\tanh F((x+y)/2)$, which gives concavity by continuity.

On trees, Ayuso Ventura and Berger \cite[Proposition 2.1 and \S2.2.2]{avb} give the recursion with branch map $x\mapsto L(pL^{-1}(x))$, $p=w/(w+q)$. This map is increasing and concave for $q\le2$. Fields are added to the messages, equivalently by attaching leaves wired to $g$, so concavity propagates. Their expansion shows why \eqref{eq:radial} fails near zero for $q>2$. On one edge $sy$ with $0<p<1$ and field $h$ only at $y$,
\[
 L(m_s)=L(pL^{-1}(h))=ph+\frac{(q-2)p(1-p)}{2q}h^2+O(h^3).
\]

\paragraph{Small scales from earlier work.}
Write $t_0=\delta/500$ and $a_0=(t_0+5t_0^2)/10$ for $1<q<2$. In Wu and Yang \cite[(5.2), (5.3), (5.12) and the display before (5.13)]{wy} add two isolated, field-free vertices of unit weight, one in each designated set. Give ordinary vertices weight zero and use threshold one. The two isolated clusters guarantee separation and no original cluster is large. This gives \eqref{eq:set} with mark coefficient $a_0$ and exponent $t_0^2$, and \eqref{eq:singleton} with $a_0$ in place of $d_*$. In particular, for $0<c\le a_0$, setting $X=e^{-cH_{C_s}}$ as a function of the ordinary edges,
\[
 R(m_s(cH))=
 \frac{E_{P_{cH}}[X/(1+rX)]}{E_{P_{cH}}[1/(1+rX)]}
 \le E_{P_{cH}}X\le \E_0X
 \le (\E_0 e^{-a_0 H_{C_s}})^{c/a_0}\le R(m_s(H))^c.
\]
The first inequality uses opposite monotonicity in $X$, the next FK comparison and the third Jensen. We now prove the full range by comparing opposite colors at \emph{different} scales.

\subsection{Color sums and the edge shift}\label{sec:shift}
For an auxiliary field $B\ge0$, define $Y^\pm(H,B)$ by summing $\prod_{e\in A} w_e$ over ordinary configurations, multiplying by the following factors for each component $C$. Its color is active or inactive and we sum both choices.
\[
\begin{array}{c@{\qquad}cc@{\qquad}l}
\toprule
 &\text{active}&\text{inactive}&\text{total}\\
\midrule
 +& e^{H_C+B_C}&r&e^{H_C+B_C}+r\\
 -& e^{-B_C}&e^{H_C}-\delta&e^{H_C}+e^{-B_C}-\delta\\
\bottomrule
\end{array}
\]
All factors are nonnegative. In $Y_s^\pm$ force the component of $s$ active and multiply by $q$ once. Let $Z_H=Y^+(H,0)=Y^-(H,0)$. Then
\begin{equation}\label{eq:color}
 Y_s^+(H,0)=Z_H(1+r m_s(H)),\qquad Y_s^-(H,0)=Z_H(1-m_s(H)).
\end{equation}

We recall the mechanism of Wu and Yang \cite[\S5.4, (5.9)--(5.11)]{wy}. Fix a positive edge $e=sy$ of weight $w$, and put $w_z=1+w-e^z$. For a rooted sum $Y=Y_s^\sigma(T,\alpha B)$, $\sigma=\pm1$, write $Y_0(x)$ for deletion with $B$ changed to $B+x\ind_y$ before multiplication by $\alpha\ge0$, and $Y_1$ for contraction, adding the fields at identified vertices. Then
\begin{equation}\label{eq:split}
 Y=Y_0(x)+w_{\sigma\alpha x}Y_1 .
\end{equation}
Indeed the change of the deleted sum is $(e^{\sigma\alpha x}-1)$ times its part with $y$ active. This part is exactly $Y_1$ because active factors multiply, also when $s,y$ were already joined by another path. Loops contribute the same factor $1+w$ to every sum.

Here is how we will combine splits. Suppose a product inequality has the same total exponent on each side. Take the root of that degree to obtain weighted geometric means. Each is at least the sum of the means of its deletion and contraction terms, by H\"older. On the left this is equality if the two factors allocate the same fraction to contraction. We choose $x$ for that equality and check the inequality for the contraction weights separately. This reduces the assertion to the two smaller graphs.

\subsection{A subadditive cost for unrooted components}
We claim, for either all unrooted sums or all sums rooted at the same $s$,
\begin{equation}\label{eq:rayY}
 Y^+(H,B)^c\,Y^-(cH,cB)\ \le\ Y^+(cH,cB)\,Y^-(H,B)^c.
\end{equation}
For the unrooted version put
\[
 \zeta(h,b)=\log\frac{e^h+r e^{-b}}{e^h-\delta+e^{-b}}\qquad(h,b\ge0).
\]
This cost is nonnegative, zero at $b=0$, decreasing in $h$ in the weak sense, and concave in $b$. In fact, writing $u=e^h$, $z=e^{-b}$ gives
\[
 \partial_b\zeta=\frac{\delta(u+r)z}{(u+rz)(u-\delta+z)} ,
\]
nondecreasing in $z$ since $u(u-\delta)\ge r z^2$. Thus $\zeta(ch,cb)\ge c\zeta(h,b)$. Subadditivity in $b$ at $h=h_1+h_2$, followed by decreasing $h$ in each summand, gives
\[
 \zeta(h_1+h_2,b_1+b_2)\le\zeta(h_1,b_1)+\zeta(h_2,b_2).
\]
Hence $W=\exp(-\sum_C\zeta(H_C,B_C))$ is increasing under opening edges. Multiplication of cluster factors gives
\[
 Y^-(H,B)/Y^+(H,B)=e^{-B_V} E_{P_{H+B}}W.
\]
For the scaled cost $W_c$ we have $W_c\le W^c$. Consequently
\[
 E_{P_{c(H+B)}}W_c\le E_{P_{H+B}} W^c\le (E_{P_{H+B}}W)^c
\]
by FK comparison and Jensen. The deterministic exponentials cancel, proving \eqref{eq:rayY}.

\subsection{Ordering the two rooted fractions}
\begin{lemma}\label{lem:active}
Let $D,H,B\ge0$. In the coloring with factors $e^{D_C-B_C}$ and $e^{H_C}-\delta$, the probability that $y$ is active is at most that with factors $e^{D_C}$ and $r$, for any vertex $y$.
\end{lemma}
\begin{proof}
Multiply all weights of the first model by $e^{B_V}$. The active factor becomes $e^{D_C}$ and the inactive factor becomes $r+\Delta_C$, where
\[
 \Delta_C=e^{B_C}(e^{H_C}-\delta)-r\ge0 .
\]
Expand the product, marking each inactive component that takes the term $\Delta_C$. Given the collection of marked components, all edges leaving them are closed. On the induced graph $J$ of the remaining vertices the factors are exactly $e^{D_C}$ and $r$, so the conditional law there is the second model on $J$. A marked vertex is inactive. For $y\in J$ the conditional active probability is $(1+r m_y^J(D))/q$ by \eqref{eq:color}, at most $(1+r m_y(D))/q$ by domain monotonicity. Averaging proves the assertion, including at $q=1,2$.
\end{proof}

Conditional on the set of active vertices, active-to-active edges are independent with parameters $w_e/(1+w_e)$ since active factors multiply. In a rooted sum the open fraction of $e=sy$ is therefore this parameter times the probability that $y$ is active. Sum out the active root. At each active neighbor $i$ this contributes $e^{D_i}$, where $D_i$ is the total rate from $s$ to $i$, while edges to inactive neighbors must be closed. The lemma bounds the active probability for $Y_s^-(cH,cB)$ by the plus probability at field $D$, hence by that at $D+H+B$ off $s$. The latter is the probability for $Y_s^+(H,B)$. Thus the open fraction in the plus sum is at least that in the minus sum.

\begin{proof}[Proof of Theorem~\ref{thm:ray}]
Prove rooted \eqref{eq:rayY} by induction on $|V|+|E|$. Drop zero-rate edges and factor out loops. If $s$ is isolated its factors cancel, leaving the unrooted inequality. Otherwise split at $e=sy$ as in \eqref{eq:split}. At $x=0$ the plus contraction fraction on the left is at least the minus fraction. At $x=\log(1+w)$ the former is zero. All four terms split nonnegatively throughout, so a common $x$ equalizing the two left fractions exists. The required weight bound is
\[
 w_x^c w_{-cx}\le w_{cx} w_{-x}^c .
\]
Indeed $F(z)=\log(w/w_z)$ has increasing second derivative $(1+w)e^z/w_z^2$. Thus $F(x)-F(-x)$ is convex for $x\ge0$ in the interior of the range and vanishes at zero. Scaling gives the bound, including the endpoint by continuity. Apply induction to deletion with the shifted field and to contraction with the original fields. The geometric-mean argument after \eqref{eq:split} proves \eqref{eq:rayY}. Now take $B=0$ and use \eqref{eq:color}.
\end{proof}

\section{A sharp singleton bound and a comparison for sets}\label{sec:marks}
We prove Theorem~\ref{thm:wire} by a single induction with a parameter interpolating between the two estimates. Throughout, $1<q<2$. Define
\[
 I(z)=\log\frac{e^z+r}{q}-\frac zq,\qquad
 \Phi_G(B)=\log\frac{Y^+(0,B)}{Z_0}-\frac{B_V}q
           =\log\E_0\exp\Big(\sum_C I(B_C)\Big).
\]
Signed fields in $\Phi$ are interpreted by this last algebraic formula. For $B\ge0$, $0\le t\le1$ and induced subgraphs $J$ we have
\begin{equation}\label{eq:phi}
 \Phi_G(-B)\ge\Phi_G(B),\qquad
 \Phi_J(B)\le\Phi_G(B),\qquad
 \Phi_G(tB)\ge t^2\Phi_G(B).
\end{equation}
For the first, $I(-x)-I(x)$ has derivative
$\frac rq(e^x-1)[(1+r e^x)^{-1}-(e^x+r)^{-1}]\ge0$ on $x\ge0$.
For the other two integrate $\partial_{B_i}\Phi_G=(r/q)m_i(B)$, first using domain comparison and then $m_i(tB)\ge t m_i(B)$ from Theorem~\ref{thm:ray}. See also Wu and Yang \cite[(5.1), (5.15)]{wy} for the first two facts and the derivative.

Fix $S\subset V$ and put
\[
 A_u=Z_0\E_0e^{-uH_{C(S)}},\qquad N=Z_H\Prb_H(S\miss g).
\]
In $N$ each cluster meeting $S$ has factor $q$. For $r\le\alpha\le1$ put
\[
 u=\frac{1-r\alpha}{q^2},\qquad v=\frac{ur}{\alpha},\qquad \kappa=qu .
\]
The table gives the endpoints and the identities valid throughout the interval.
\begin{equation}\label{eq:par}
\begin{array}{lccccc}
\toprule
 &u&v&\alpha&\kappa&u-v\\
\midrule
\text{singleton estimate}&d_*&d_*&r&\delta&0\\
\text{set estimate}&d_*/q&r d_*/q&1&d_*&d_*^2\\
\bottomrule
\end{array}
\qquad
\begin{aligned}
 v\alpha&=ur,\\
 \kappa&=u+v\alpha,\\
 u&=\kappa^2+v\alpha^2 .
\end{aligned}
\end{equation}
Here $v\le u\le d_*$. The mark coefficient $u$ is largest at $\alpha=r$, while
$u-v=(1+r^2-r(\alpha+\alpha^{-1}))/q^2$ is largest at $\alpha=1$. We claim, for all $H,B\ge0$, that
\begin{equation}\label{eq:common}
 A_u\, Y^+(H,B)^u
 \ \le\ Y^+(0,\kappa B)\,Y^-(H,\alpha B)^v\,N^{u-v}
\end{equation}
both unrooted and with all three $Y$'s rooted at the same $s\in S$. The two remaining sums $A_u,N$ never acquire a root.

\paragraph{Rooted step.}
Assume both versions on smaller graphs. Discard zero-rate edges and factor out loops. For an isolated root remove it and apply the unrooted version to $S\setminus\{s\}$. The root contributes $q e^{-uH_s}$ to $A_u$, $q$ to $N$ and the three active factors times $q$ to the $Y$'s. They cancel by \eqref{eq:par}. Otherwise split at $e=sy$ in \eqref{eq:common}. The sums $A_u,N$ have ordinary deletion and contraction terms with coefficient $w$ on contraction and with $S$ mapped to its image. The three other coefficients in order are $w_x,w_{\kappa x},w_{-\alpha x}$.

At zero shift the open fraction of $A_u$ is at most that of $Y_s^+(H,B)$. Indeed relative to free FK the former has a decreasing tilt, while the latter has an increasing tilt by the two merger inequalities
\[
 (e^a+r)(e^b+r)\le q(e^{a+b}+r),\qquad e^b+r\le q e^b
 \quad(a,b\ge0),
\]
the second for a merger into the root. Apply positive association in the free law. At $x=\log(1+w)$ the plus fraction vanishes. Choose the equalizing shift as before. The coefficient bound
\[
 w w_x^u\le w_{\kappa x} w_{-\alpha x}^v w^{u-v}
\]
follows from $u F(x)\ge F(\kappa x)+vF(-\alpha x)$ with $F$ from the radial proof. Initial values and derivatives match by $\kappa=u+v\alpha$ and the left second derivative dominates by $u=\kappa^2+v\alpha^2$ and increasing $F''$. Combine the two smaller-graph inequalities as in Section~\ref{sec:shift}.

\paragraph{Removing the root.}
On the present graph take $B=0$ in the rooted inequality. By \eqref{eq:color},
\begin{equation}\label{eq:rootzero}
 \frac{A_u}{Z_0}
 \le \frac{(1-m_s(H))^v}{(1+r m_s(H))^u}\,\Prb_H(S\miss g)^{u-v}.
\end{equation}
Dropping the fraction proves unrooted \eqref{eq:common} at $B=0$, also true directly for $S=\varnothing$.

To vary $B$, sample the ghost model at field $H$. Let $U$ be the ordinary vertices in the ghost cluster and $J$ the graph induced by $V\setminus U$. Conditional on $U$ the edges on $J$ have free zero-field law, by factorization across the closed cut. Summing over ghost hits gives
\begin{align*}
 e^{-B_V/q}\frac{Y^+(H,B)}{Z_H}
   &=\E_H T_+,\quad & T_+&=\exp\big(rB_U/q+\Phi_J(B)\big),\\
 e^{\alpha B_V/q}\frac{Y^-(H,\alpha B)}{Z_H}
   &=\E_H T_-,& T_-&=\exp\big(\alpha B_U/q+\Phi_J(-\alpha B)\big).
\end{align*}
For clarity, before centering, a cluster hitting $g$ contributes the extra multiplier $e^{B_C}$ in the plus ratio and $1$ in the minus ratio. A missing cluster contributes $(e^{B_C}+r)/q$ or $(e^{-\alpha B_C}+r)/q$, respectively. Multiplication and conditioning on $U$ give the formulas.

The terms on $U$ cancel in $u\log T_+-v\log T_-$ by $ur=v\alpha$. By \eqref{eq:phi},
\[
 u\Phi_J(B)-v\Phi_J(-\alpha B)
 \le (u-v\alpha^2)\Phi_J(B)
 \le \Phi_G(\kappa B).
\]
Hence $T_+\le e^{\Phi_G(\kappa B)/u}T_-^{v/u}$ pointwise. Since $v/u\le1$, Jensen gives
$(\E_H T_+)^u\le e^{\Phi_G(\kappa B)}(\E_H T_-)^v$.
The centering cancels by $\kappa=u+v\alpha$. This supplies exactly the ratio needed to pass from zero to arbitrary $B$ in unrooted \eqref{eq:common}. The induction starts at the empty graph.

\paragraph{Target wiring and sharpness.}
With $S=\{s\}$ the right side of \eqref{eq:rootzero} is $R(m_s(H))^u$, giving \eqref{eq:singleton} at $\alpha=r$. For general $S$ the choice $\alpha=1$ retains the power $u-v=d_*^2$ of the joint miss probability, giving \eqref{eq:set}. Send the field on $T$ to infinity, keeping it zero elsewhere. The field edges to $T$ become open with probability tending to one and so wire $T$. Thus
\[
 \FK^\fr(s\miss T)\le R(\FK^T(s\conn T))^{d_*},
 \qquad \FK^\fr(S\miss T)\le \FK^T(S\miss T)^{d_*^2}.
\]
The second derivative of $R(u)^{d_*}$ has sign $qd_*-\delta-2ru=-2ru$ on $(0,1)$. Its tangent at zero is $1-\delta u$, proving \eqref{eq:sharp}.

For the network limit follow Pei \cite[proof of Theorem 1]{network}. In an exhaustion $(\Lambda_M)$ take $s\in\Lambda_R$ and wire $T=\Lambda_M\setminus\Lambda_R$. Infinite free escape from $\Lambda_R$ dominates the free finite hit. The wired finite hit tends, as $M\to\infty$, to that of the wired box $\Lambda_R$ because its finitely many exterior rates converge by summability. This last hit dominates wired infinite escape from $\Lambda_R$ by exterior identification in larger volumes and approximation by finite paths. Now let $R\to\infty$. On the regular tree of degree $b+1\ge3$ with constant couplings, Pei \cite[Proposition 3(i), (8)--(9)]{network} proves that the ratio of free to wired densities tends to $2-q$ as the strength decreases to criticality from above. Any better finite bound would also survive the exhaustion. This proves Theorem~\ref{thm:wire}. At $q=2$ no positive universal factor is possible \cite[Proposition 3(ii)]{network}.

\paragraph{Which scales are needed?}
The full radial inequality is convenient in \eqref{eq:phi}, but the comparison proof can be closed independently. On the current graph \eqref{eq:rootzero} for a singleton, followed by the tangent bound for $R^u$ ($u\le d_*$), gives $\E_0(1-e^{-uH_{C_s}})\ge qu\,m_s(H)$. For $0\le t\le qu$, the conditional hit formula, $e^z+r\ge qe^{z/q}$ and FK comparison therefore give
\[
 m_s(tH)\ge\E_0(1-e^{-tH_{C_s}/q})
       \ge \frac{t}{qu}\E_0(1-e^{-uH_{C_s}})\ge t\,m_s(H).
\]
This holds on every induced subgraph by induction or the current rooted step. Put $A(t)=\Phi_J(tB)$ and make the change of variables
\[
 x(t)=\sqrt{ut^2-v\min(t,\alpha)^2},\qquad 0\le t\le1 .
\]
By \eqref{eq:par}, $x(t)/t$ is nondecreasing up to $\kappa$. For $x=x(t)>0$, applying the preceding estimate at scale $x/t$ in $A'(t)=(r/q)\sum_{i\in J} B_i m_i^J(tB)$ gives $A'(x)/x\ge A'(t)/t$. Integrating with $x\,dx=(u-v\ind_{\{t<\alpha\}})t\,dt$ gives
\[
 \Phi_J(\kappa B)\ge u\Phi_J(B)-v\Phi_J(\alpha B).
\]
For $\alpha=r$ the first piece has zero weight and on the second $x=\sqrt{d_*(t^2-r^2)}$. The sign and domain comparisons in \eqref{eq:phi} now complete the unrooted step for all $\alpha$.

\section{Pressure contacts and equality on lattices}\label{sec:lattice}

\subsection{Normalization and limits}
For a finite graph, possibly with ghost, write $\mathcal Z$ for the FK partition sum including every vertex and edge. For $q>1$ use the pressure normalization
\[
 P=\frac q r\left(\log\mathcal Z-|V_{\rm all}|\log q-\frac1q\sum_e K_e\right).
\]
The sum includes field rates. For an edge $xy$ let $\tau(x,y)$ denote the probability that its endpoints are connected by any path, including through $g$. Then
\begin{equation}\label{eq:deriv}
 \partial_{K_{xy}}P=\tau(x,y),\qquad \partial_{H_i}P=m_i .
\end{equation}
Indeed, conditional on the other edges, the log derivative of the corresponding edge sum is $1$ if the endpoints are connected off the edge and $e^{K_{xy}}/(e^{K_{xy}}+r)$ otherwise. These are $(1+r\,\Prb(x\conn y\mid\text{other edges}))/q$ in both cases. Differentiation and averaging give \eqref{eq:deriv}, including one-sided derivatives at zero.

On $\Z^d$ write $K_z=K_{-z}$ for the rate at displacement $z\ne0$. Let $\Lambda$ run through cubes. In free volume use uniform field $h\ge0$ and in wired volume identify the exterior with $g$, adding $\sum_{y\notin\Lambda} K_{y-i}$ to the rate at $i$. One can keep the exterior and actual field edges separate as parallel edges. Write $M_K^i(h)$ for the limiting probability at the origin of hitting $g$ under boundary $i=\fr,\wi$. The finite values increase with volume for free boundary and decrease for wired. At zero field,
\[
 M_K^\fr(0)=0,\qquad M_K^\wi(0)=\FK_K^\wi(0\conn\infty).
\]
For the second identity the wired box hit dominates infinite wired escape from that box. Conversely a hit in a large wired box requires escape from each fixed inner box. To pass this event to the limit, truncate jumps out of the inner box to a larger cube. The error is bounded by the sum of rates from the inner box to beyond the larger cube, which vanishes. Then grow the inner box. This works also for hits from any fixed finite set.

At $h>0$ these limits are actual ghost-hit probabilities. For free boundary use finite paths. For wired boundary the same upper approximation allows either a ghost hit or an infinite ordinary component avoiding $g$. The latter has probability zero. Indeed each direct field edge has conditional opening probability at least $(e^h-1)/(e^h+r)>0$, also in the limit by testing on cylinders. Given the ordinary edges, the probability of avoiding all field edges on any infinite component is therefore zero, by testing finitely many of its vertices at a time. This argument also applies off a specified edge.

There is a common limit $p_K(h)$ of $P/|\Lambda|$ for both boundaries. Disjoint free boxes glued only at the ghost factorize with the above normalization. Tiling a large cube by copies of a fixed cube and adding the remaining rates gives the lower bound by the pressure per site of that fixed cube up to vanishing boundary volume, since the derivatives in \eqref{eq:deriv} lie in $[0,1]$. This proves convergence to the supremum, bounded by $h+\frac12\sum_z K_z$. The total rate to the exterior is $o(|\Lambda|)$ by summability and the vanishing boundary fraction for each fixed displacement, so wired and free limits agree. Averages of one-point functions converge to the center limits by comparison with fixed-radius boxes at interior sites and with full exhaustion. Thus
\begin{equation}\label{eq:p}
 p_K(h)-p_K(0)=\int_0^h M_K^i(s)\,ds\qquad(i=\fr,\wi).
\end{equation}
This pressure is convex in $h$ by monotonicity, and both limiting functions are subgradients at positive fields. The wired value decreases to $M_K^\wi(0)$ as $h\downarrow0$ by commuting the two infima over field and volume. The same reasoning gives right continuity of the wired zero-field density as a function of strength.

\paragraph{Mixing.}
Both zero-field limits are mixing under translations, as is the free law with a fixed positive field. We recall the argument of Pei \cite[Lemma 10]{network}. Approximate the probability of an increasing cylinder $B$ by its probability in a box with the specified boundary, with error at most $\epsilon$. Conditional on a cylinder $A$ disjoint from a distant translate of that box, the probability of the translated $B$ is at least the free box probability in the free case, and at most the wired one in the wired case. This follows by conditioning exterior edges in finite volume and passing to the limit. A common ghost alone does not change the product law for disjoint free boxes. Apply the same one-sided bound on $A^c$ to get an absolute covariance bound by $\epsilon$. Linear combinations and approximation in probability extend mixing to all events. In particular the zero-field limits are ergodic.

\subsection{Two contacts with the same quadratic upper bound}
For $0<h_1<h_2$, Theorem~\ref{thm:ray} and monotonicity give
\[
 0\le M_K^i(h_2)-M_K^i(h_1)\le (h_2-h_1)/h_2 .
\]
In a wired box, retaining the exterior rates when scaling the uniform field down only increases the hit probability compared with scaling all rates to the ghost. By \eqref{eq:p} the two continuous functions agree for all $h>0$. Write their common value as $M_K(h)$.

Assume now that $K$ has infinite support and set
$f=\FK_K^\fr(0\conn\infty)$, $w=\FK_K^\wi(0\conn\infty)$.
We have $0\le f\le w<1$, since isolation has probability at least $\exp(-\sum_z K_z)$. Choose supported displacements $z_n$ escaping to infinity, set $k_n=K_{z_n}$ and choose $0<\epsilon_n\le1/2$ decreasing to zero. Reduce $K_{\pm z_n}$ by $\ell_n=\epsilon_n k_n$, calling the new interaction $G_n$. Each site accounts for one unoriented reduced edge in the volume limit. Define
\[
 U_n(t)=\frac{p_{G_n}(t\ell_n)-p_K(0)}{\ell_n},\qquad t\ge0.
\]
We show that, for each fixed $t$,
\begin{equation}\label{eq:tangent}
 \max\{ft-f^2,wt-w^2\}\ \le\ \liminf_n U_n(t)
 \ \le\ \limsup_n U_n(t)\ \le\ t^2/4 .
\end{equation}

\paragraph{The free lower bound.}
Suppress $n$ temporarily. In a finite free box take the partition ratio at $(G,h)$ and $(K,0)$, where $h=t\ell$. After summing the ghost edges it is the expectation under free $K$ of
\[
 \left(\frac{e^{k-\ell}-1}{e^k-1}\right)^{N_{\rm open}}
 \prod_C\frac{e^{h|C|}+r}{q},
\]
where $N_{\rm open}$ counts open edges of the reduced displacement. Bound the log of this expectation below by the expectation of its log and restore the affine terms in $P$. For each affected edge $e=xy$, Taylor expansion of $\log(e^k-1)$ gives normalized contribution
\[
 -\ell\,\tau_{K,\Lambda}^\fr(x,y)+O_q(\epsilon\ell).
\]
Indeed its second derivative is bounded in modulus by $O(1/k^2)$ on $[k/2,k]$, the opening probability is at most $k$, and the linear term follows from \eqref{eq:deriv}. The field contribution per vertex in a component of size $j$ is
\[
 \frac{q}{rj}\left(\log\frac{e^{hj}+r}{q}-\frac{hj}{q}\right)
 \ge \max\left(0,h-\frac{q\log q}{rj}\right).
\]
Fix $n,h$ first. In the volume limit the fraction in clusters of size at least $J$ tends in expectation to $\FK_K^\fr(|C_0|\ge J)$, by comparison with fixed free boxes and exhaustion. Then send $J\to\infty$. We obtain
\[
 U_n(t)\ge ft-\FK_K^\fr(0\conn z_n)-O_q(\epsilon_n).
\]
The connection probability is at most $f^2+o(1)$ by mixing of infinite-cluster membership and vanishing probability that a finite cluster of the origin reaches $z_n$.

\paragraph{The wired lower bound.}
Fix $h_0>0$. Once $t\ell_n\le h_0$, interpolate the reduced interaction in free boxes at field $t\ell_n$. The derivatives are bounded above by the two-point function at $(K,h_0)$. By \eqref{eq:p}, $p_K(t\ell_n)\ge p_K(0)+wt\ell_n$, so
\[
 U_n(t)\ge wt-\FK_{K,h_0}^\fr(0\conn z_n).
\]
At fixed $h_0$ the last probability tends to $M_K(h_0)^2$. The two ghost hits mix, and a common component missing the ghost is finite almost surely. Take $n\to\infty$ before $h_0\downarrow0$ to obtain $wt-w^2$.

\paragraph{The upper bound.}
For each $n$ interpolate in free boxes along $(K+s(G_n-K),st\ell_n)$ for $0\le s\le1$. By positive association $\tau(x,y)\ge m_x m_y$ via the two ghost hits. Divide the pressure derivative by volume and $\ell_n$. At fixed $s$ its limiting upper bound is $tM-M^2$ with $M=M^\fr_{K+s(G_n-K)}(st\ell_n)$, by the interior one-point comparison applied at both ends of each reduced edge. The derivatives after division are bounded by $t+1$ in modulus. Integration gives $U_n(t)\le\int_0^1(tM-M^2)\,ds\le t^2/4$. Only finite-volume differentiation was used.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,line cap=round]
\begin{scope}[x=3.48cm,y=3.5cm]
\node[anchor=west,font=\small\bfseries] at (-.13,1.15) {(a) Pressure and its two lower bounds};
\draw[->] (-.04,0)--(1.96,0) node[right] {$t$};
\draw[->] (0,-.30)--(0,1.03);
\draw[gray,densely dashed] (.6,0)--(.6,.09) (1.5,0)--(1.5,.5625);
\draw[teal,thick] (0,-.09)--(1.85,.465) node[right] {$ft-f^2$};
\draw[warm,thick,dashed] (.36,-.2925)--(1.85,.825);
\draw[deepblue,very thick,domain=0:1.85,samples=60] plot (\x,{\x*\x/4});
\draw[deepblue,thin] (1.26,.76)--(1.63,.664);
\node[deepblue,anchor=east] at (1.28,.78) {$t^2/4$};
\node[warm,anchor=west] at (1.65,.68) {$wt-w^2$};
\fill[teal] (.6,.09) circle (1.8pt);
\fill[warm] (1.5,.5625) circle (1.8pt);
\node[below left,inner sep=2.6pt] at (.6,0) {$2f$};
\node[below] at (1.5,0) {$2w$};
\end{scope}
\begin{scope}[shift={(9.15,0)},x=6.8cm,y=1.72cm]
\node[anchor=west,font=\small\bfseries] at (-.08,2.34) {(b) Incompatible field values};
\draw[->] (0,0)--(.96,0) node[right] {$u$};
\draw[->] (0,0)--(0,2.08);
\draw[gray,densely dashed] (.3,0)--(.3,.49644) (.75,0)--(.75,1.70475);
\draw[deepblue,very thick,domain=0:.82,samples=65] plot (\x,{ln((1+.5*\x)/(1-\x))});
\draw[warm,thick,dashed] (0,0)--(.75,1.70475);
\draw[teal,very thick] (.3,.49644)--(.3,.68190);
\draw[warm] (.23,1.17)--(.3,.68190);
\node[warm,anchor=south] at (.23,1.17) {$(f/w)L(w)$};
\draw[deepblue] (.47,.33)--(.3,.49644);
\node[deepblue,anchor=west] at (.46,.33) {$L(f)$};
\fill[deepblue] (.3,.49644) circle (1.8pt);
\fill[warm] (.3,.68190) circle (1.8pt);
\fill[warm] (.75,1.70475) circle (1.8pt);
\node[anchor=east,warm] at (.73,1.82) {$L(w)$};
\node[below] at (.3,0) {$f$};
\node[below] at (.75,0) {$w$};
\end{scope}
\end{tikzpicture}
\caption{Why two positive densities cannot differ. Panel (a) uses hypothetical values $f=0.30$ and $w=0.75$. At each contact the upper parabola fixes the slope of the rescaled pressure in the limit. In (b), drawn for $q=3/2$, the radial inequality would require the lower dot at $f$ to lie at least as high as the upper one. The plotted curves are analytic bounds, with no fitted data.}\label{fig:contacts}
\end{figure}

\paragraph{Equality of the densities.}
For $a=f,w$, \eqref{eq:tangent} forces $U_n(2a)\to a^2$. At $a>0$ the convexity secants at $2a\pm\epsilon$ squeeze any subgradient at $2a$ in the limit between $a-\epsilon/4$ and $a+\epsilon/4$. Thus
\[
 M_{G_n}(2a\ell_n)\longrightarrow a .
\]
If $0<f<w$, using \eqref{eq:radial} at ratio $f/w$ would give $L(f)\ge(f/w)L(w)$, contradicting strict convexity (Figure~\ref{fig:contacts}). This is where the range of scales matters. For $1<q<2$ and $w>0$ the singleton miss bound of Section~\ref{sec:marks} even gives
\[
 f\ge 1-R(w)^{d_*}>\delta w
\]
by the same exhaustion and the strict tangent bound. Thus the ratio $f/w$ lies beyond the range $c\le\delta$ of the independent comparison there.

If $0=f<w$, then $U_n(0)\to0$ and for $0<t<2w$
\[
 \liminf_n M_{G_n}(t\ell_n)\ \ge\
 L^{-1}\left(\frac{t}{2w}L(w)\right)>t/2 .
\]
Integrating and using Fatou gives $\liminf_n(U_n(2w)-U_n(0))>w^2$, a contradiction. Hence $f=w$.

\subsection{From densities to edge laws}\label{sec:laws}
For the nearest-neighbor model on $\Z^d$, $d\ge2$, see Grimmett \cite[Theorem 5.16(c), (5.20)--(5.28)]{grimmett} for the passage from equal densities to equal laws. We likewise compare infinite-cluster vertex sets in an ordered coupling, allowing here for unbounded jumps and infinitely many possible neighbors.

At zero field assume the support generates $\Z^d$. Each limit has at most one infinite cluster almost surely. We adapt the counting argument of Burton and Keane \cite[proof of Theorem 2]{bk}, cf. \cite{gkn} for the general uniqueness problem. The elementary conditional opening bounds pass to the limits by cylinder tests. In particular degrees are almost surely finite and a prescribed finite pattern on supported edges costs positive conditional probability. Closing all remaining edges incident to a fixed finite set also costs positive conditional probability by summability. The number of infinite clusters is constant by ergodicity. A finite number greater than one could be reduced by opening a fixed finite path meeting two of them on an event of positive probability.

If there were infinitely many, a finite connected set in the support graph would meet three with positive probability. On a positive subevent fix three exit edges into distinct infinite outside components, using local finiteness of the open graph. Close all other exits and arrange the interior as a minimal tree joining the three exits, possible at positive cost. Some interior vertex then separates three infinite branches upon removal. Translation invariance gives a positive density in expectation of such vertices. In a cube, keep the open interiors and give each open exit its own terminal leaf. Each separating vertex inside separates at least three groups of terminals. In each component take a spanning tree and prune leaves other than terminals. Every such vertex still has degree at least three. Their count is bounded by the number of open exits by the tree degree sum, whereas the expected number of exits is $o(|\Lambda|)$. This contradiction proves uniqueness.

Off any specified edge there is still at most one infinite component almost surely, since closing the edge has uniformly positive conditional probability. The finite one-edge conditional formula therefore passes to both limits. More explicitly, bound alternative connection below by a path inside a fixed cube and above by such connection with the exterior identified. Truncate jumps from the fixed cube before passing to the limit, as for the exterior hit. As the cube grows the tests agree almost surely since a discrepancy would require two distinct infinite components. With a positive uniform field the same argument identifies the exterior with $g$, and every infinite ordinary component hits $g$ even off a specified edge. For the upper test a vertex reaching arbitrarily far without a ghost hit would have to lie in such a component. This proves the conditional formula by testing against cylinders off the edge.

Couple the free law below the wired law. At positive field, equality of the one-point functions makes the ghost vertex sets identical almost surely. A disputed ordinary edge $xy$ could be left untouched while forcing $xg$ open and every other edge at $y$, including $yg$, closed in both samples. For this operation first restrict to a positive subevent on which all but a fixed finite list of edges at $y$ are already closed in the upper sample. Then perform coupled single-edge conditional resamplings with common uniform variables. Run the fixed list of updates on the entire coupling. Each preserves both marginals and the order. On the chosen subevent the desired outcomes have positive joint probability by the uniform single-edge bounds. The resulting ghost sets would differ. If a field edge $yg$ itself differs, close all ordinary edges at $y$ in the same way. This proves positive-field equality.

At zero field with $f=w>0$, the infinite-cluster vertex sets coincide in the ordered coupling. Suppose $xy$ differs with positive probability. Removing $y$ still leaves an infinite component in the lower configuration by ergodicity and finite degree. The support graph off $y$ is connected. Translate any finite path between two vertices other than $y$ by a sufficiently large supported displacement so it avoids $y$, then join the endpoints back by two supported edges. By countability, on a positive subevent a fixed such path goes from $x$ to a lower vertex reaching infinity off $y$. Force that path open in both samples and all other edges at $y$ except $xy$ closed as above. The lower connection off $y$ survives, making $y$ isolated below and infinite above, a contradiction.

Finally if $w=0$, condition in finite wired volume on the boundary cluster. Its complement is free, so an increasing cylinder on a fixed vertex set has probability at most its infinite free probability plus the chance that the set meets the boundary cluster \cite[proof of Corollary 2]{network}. The latter tends to zero. This concludes Theorem~\ref{thm:lattice}. At strength zero both laws are trivially empty.

\section{Deleting a layer of bonds}\label{sec:pressure}
The preceding Jensen bound reduces a vanishing fraction of one rate. For the inverse-square problem we may have to remove a fixed fraction at many distances. Its second-order error could then be of the same order as the desired pressure difference. We give a separate argument.

\begin{proposition}[Pressure loss]\label{prop:loss}
Suppose $1<q<2$ and $K$ satisfies the connected infinite-support hypothesis of Theorem~\ref{thm:lattice}. Write $\theta$ for the common zero-field density. For symmetric translation-invariant deletions $0\le D_n\le K$ put
\[
 G_n=K-D_n,\qquad \ell_n=\tfrac12\sum_{z\ne0}D_n(z)>0,\qquad \ell_n\to0 .
\]
Then
\begin{align}
 M_{G_n}(t\ell_n)&\longrightarrow\theta\quad(t>0),\label{eq:weak}\\
 \liminf_n\frac{p_K(0)-p_{G_n}(0)}{\ell_n}&\ge\theta^2.\label{eq:loss}
\end{align}
If $\sum_{z\in A}D_n(z)=o(\ell_n)$ for each finite $A$, the quotient converges to $\theta^2$.
\end{proposition}

For Ising, Bhattacharya \cite[Theorem S2.2]{bh} obtained the response for escaping deletions using Lee--Yang theory. The lower bound without the escape assumption is isolated by Pei \cite[Lemma 3.2 and \S7]{heavy}. In the line notation $\ell_n=\sum_{j\ge1} D_n(j)$. Pei's pressure is $\widehat p_K=(1-1/q)p_K(0)$. Thus \eqref{eq:loss} gives exactly \cite[(7.1)]{heavy} under the hypotheses above, with wired density and no escape assumption. In his normalization this reads
\[
 \widehat p_K-\widehat p_{G_n}\ge (1-1/q)\,\FK^\wi_K(0\conn\infty)^2\,\ell_n-o(\ell_n).
\]

\subsection{Compensating both endpoints}
On a finite graph for $q>1$ consider the ghost set $U$ and let $\tau^\fr_{V\setminus U}$ denote ordinary free connectivity on the induced complement. Conditioning as in Section~\ref{sec:marks} gives
\[
 \tau(x,y)-m_x-m_y
 =\E_H\big[\ind_{\{x,y\notin U\}}\tau^\fr_{V\setminus U}(x,y)
             -\ind_{\{x\in U\ \mathrm{or}\ y\in U\}}\big].
\]
The expression inside the expectation decreases as $U$ grows. Increasing any field $H_i$ stochastically enlarges $U$. Differentiate and commute the mixed derivatives of $P$ in \eqref{eq:deriv} to get
\[
 \partial_{K_{xy}}m_i\le\partial_{H_x}m_i+\partial_{H_y}m_i .
\]
Integrate along deletion of rates $D_{xy}$ while adding $D_{xy}$ to both endpoint fields. This can only increase every $m_i$. In wired cubes the removed exterior interaction is exactly compensated at the interior endpoint by that part of the field. The full row sum of the deletion is $2\ell_n$, hence
\begin{equation}\label{eq:restored}
 \theta\le M_{G_n}(2\ell_n)\le M_K(2\ell_n)\longrightarrow\theta.
\end{equation}
The finite comparison itself extends to $q=1$ by continuity. For the remaining argument we use $1<q<2$.

\subsection{From a wired target to independent marks}
For fields below the scale in \eqref{eq:restored} we first prove a finite comparison. Write $K=G+D$ on a finite graph and fix sets $S,T_0$. For a vertex set $C$ put $D(C)=\sum_{e:e\cap C\ne\varnothing}D_e$, counting each edge once. If $C$ is the union of the free $G$-clusters meeting $S$, then
\begin{equation}\label{eq:some}
 \E_G^\fr\big[\ind_{\{C\cap T_0=\varnothing\}}e^{-D(C)}\big]
 \le \FK_K^{T_0}(S\miss T_0)^{\,b},\qquad b=d_*^2 .
\end{equation}
The only field comparison needed here is the bound for missing a wired set in Section~\ref{sec:marks}. The inequality of Wu and Yang \cite[Lemma 2.1, (2.2)]{wy} also suffices, with $b=t_0^2$.

In the full law wired on $T_0$, expose the open edges $A$ of the parallel $D$ layer. Put $T=T_0\cup\bigcup_{e\in A}e$. Conditional on $A$, the $G$ layer has the wiring induced by $A$ and $T_0$, dominated by wiring all of $T$ together. Any path from $S$ to $T_0$ reaches $T$ along $G$ edges alone, since even its first edge in $A$ must start in $T$. Consequently
\[
 \FK_G^\fr(S\miss T)
 \le \FK_G^T(S\miss T)^b
 \le \FK_K^{T_0}(S\miss T_0\mid A)^b .
\]
Average over $A$ and apply Jensen on the right. To evaluate the left side, take an \emph{independent} free $G$ sample. For each fixed $C$ in this sample the probability that no edge of $A$ touches $C$ is at least $e^{-D(C)}$ by successive conditional closure bounds in the full law. This proves \eqref{eq:some}.

Give each vertex an independent mark with probability $1-e^{-\eta\ell_n}$, $\eta>0$. Under zero-field free $G_n$ let $A_n(S)$ be the event that a cluster meeting $S$ contains a mark. For each fixed $n$ and finite $S$ we obtain
\begin{equation}\label{eq:mark}
 \Prb(A_n(S)^c)
 \le \big(1-\FK^\wi_K(S\conn\infty)\big)^{\,b\min(1,\eta/2)} .
\end{equation}
Indeed, apply \eqref{eq:some} in an outer cube $\Lambda_M$ with $T_0=\Lambda_M\setminus\Lambda_R$ and $S\subset\Lambda_R$. Use $D_n(C)\le2\ell_n|C|$. As $M\to\infty$ the right side converges to the wired box miss probability to power $b$ by summability. On the left the event of staying inside $\Lambda_R$ and missing marks of rate $2\ell_n$ passes to free exhaustion, since its complement is witnessed by a finite path. Now let $R\to\infty$. Every infinite cluster misses the marks with probability zero, and the wired hit tends to $\FK^\wi_K(S\conn\infty)$ as in Section~\ref{sec:lattice}. This gives \eqref{eq:mark} for $\eta=2$. Apply Jensen to $e^{-2\ell_n|C|}$ for $\eta<2$ and monotonicity for $\eta>2$.

\paragraph{Transferring a hit to the origin.}
Suppose $\theta>0$. The right side of \eqref{eq:mark} tends to zero on growing cubes $S$ by ergodicity. We first keep $S$ fixed.

Couple the zero-field free samples at $G_n$ below the free sample at $K$. They converge locally in the sense that any fixed finite edge list agrees with probability tending to one. Indeed the upper law is fixed and comparison from below with any fixed free box, followed by $G_n\to K$ there and then box exhaustion, gives convergence of each opening probability. For $x\in S$ with finite $K$-cluster, the joint probability that its $G_n$-cluster is marked and its $K$-cluster is finite is at most
\[
 \E^\fr_K[\ind_{\{|C_x|<\infty\}}\min(1,\eta\ell_n|C_x|)]\longrightarrow0 .
\]
If $0$ and $x$ both belong to infinite $K$-clusters then they are connected almost surely by uniqueness. The joint probability of this event and failure of their $G_n$-connection tends to zero by restricting the connecting path to a fixed cube first. Taking a union bound over $x\in S$ gives
\[
 \liminf_n\Prb(A_n(\{0\}))\ge \theta-\limsup_n\Prb(A_n(S)^c).
\]
Only now let $S$ grow. By \eqref{eq:mark} the error vanishes. The finite-cluster estimate at $0$ gives the matching upper bound.

The ordinary marginal with field $t\ell_n$ dominates the zero-field law, and
\[
 \frac{e^z-1}{e^z+r}\ge1-e^{-z/q}\qquad(z\ge0)
\]
by $e^z+r\ge q e^{z/q}$. Thus the ghost hit dominates the independent-mark readout with $\eta=t/q$, first in finite volume and then in the limit. The upper bound $M_K(t\ell_n)\to\theta$ proves \eqref{eq:weak}, including $\theta=0$.

\subsection{The coefficient of the loss}
At a fixed field $h>0$ interpolate from $G_n$ to $K$. By \eqref{eq:deriv}, monotonicity and positive association,
\[
 p_K(h)-p_{G_n}(h)\ge \ell_n M_{G_n}(h)^2.
\]
Indeed in free boxes bound each derivative below by the product of the two ghost probabilities at $G_n$. Average first at each fixed displacement using the interior comparison, then sum by summability. The field increments are between zero and $h$ by \eqref{eq:p}. Taking $h=t\ell_n$ gives a lower bound $M_{G_n}(t\ell_n)^2-t$ for the quotient in \eqref{eq:loss}. Take $n\to\infty$, then $t\downarrow0$. Conversely, interpolation at zero field in free boxes gives
\[
 p_K(0)-p_{G_n}(0)\le
 \tfrac12\sum_{z\ne0}D_n(z)\FK_K^\fr(0\conn z).
\]
The probabilities tend to $\theta^2$ by mixing, uniqueness and finite-cluster tightness. This proves the last assertion of Proposition~\ref{prop:loss}.

\section{What a free interval contains}\label{sec:profile}
From now on the lattice is $\Z$. Let $P_K(n)$ be the normalized pressure of a free interval of $n$ sites at zero field and $p_K=p_K(0)$. We use the interval method of Bhattacharya \cite[Supplement S3--S4]{bh} in the cluster formulation of Pei \cite[\S\S4--5]{inv}. We give the details to show how the same subsequence works for both parts of every fixed cut, and where FK dependence affects the argument.

\subsection{Deficits and record lengths}
The deficit $c_K(n)=n p_K-P_K(n)$ satisfies
\begin{equation}\label{eq:deficit}
 0\le c_K(n)\le \mass_K(n),\qquad c_K(n+1)\ge c_K(n).
\end{equation}
Indeed $P_K(n+1)-P_K(n)$ is obtained by interpolating the rates from an isolated right endpoint to the preceding $n$ sites. Adding sites on the left increases each derivative at fixed interpolation parameter. Thus the increments increase to $p_K$, proving the lower and monotonicity bounds. Tile a length $Mn$ interval by $M$ blocks of length $n$. At most $M\min(j,n)$ pairs at distance $j$ cross between blocks. Their pressure derivatives are at most one. Divide by $M$ and let $M\to\infty$.

Take $K=\lambda J$ as in Theorem~\ref{thm:jump} at any $\lambda>0$ with $\theta=\theta(\lambda)>0$. For $c_0>\lambda C_-$ the sequence $c_K(2^k)-c_0 k\log2$ is unbounded below. Indeed round a subsequence realizing $C_-$ down to dyadic lengths. This only decreases $\mass_K$ and changes the logarithm by at most $\log 2$. At the successive strict lower records $N=2^k$ we therefore have
\begin{equation}\label{eq:records}
 c_K(N)-c_K(2^{-j}N)\le c_0j\log 2\qquad(0\le j\le k).
\end{equation}
This choice requires no finite upper bound on $n^2J_n$.

\subsection{Limiting cluster profiles}
Consider any intervals of lengths $n\le N$ with $n/N\to x\in(0,1]$ along the records, translated to $[1,n]$. Rank their free internal clusters $C_i$ by nonincreasing size, with fixed tie breaking and padding by empty sets, and write
\[
 \nu_i^N=N^{-1}\sum_{j\in C_i}\delta_{j/N}.
\]
The measures have masses at most $1/i$. The product of these weakly compact coordinate spaces on $[0,1]$ is compact metrizable, so subsequential limits in law exist.

\begin{lemma}\label{lem:profile}
Every such limit has $\nu_i=\theta\ind_{S_i}\,dy$ almost surely, where the $S_i$ partition $[0,x]$ up to null sets. Only finitely many are nonnull and each is a finite union of intervals up to null sets.
\end{lemma}
\begin{proof}
First $\sum_i\nu_i\le\theta\,dy$ almost surely on $[0,x]$. To see this, fix a number of ranks $k_0$ and a cluster threshold $T$. Under domination by the infinite free law, the count from those ranks in any rescaled interval is at most $k_0 T$ plus the number there with infinite-volume cluster size at least $T$. By ergodicity the latter divided by $N$ tends in probability to the interval length times $\FK^\fr_K(|C_0|\ge T)$, restricting to $[0,x]$. Use open intervals with rational endpoints and lower semicontinuity of their masses, then let $T$ and $k_0$ increase. Thus $\nu_i=\theta z_i\,dy$ with $z_i\ge0$, $\sum_i z_i\le1$ almost everywhere. Extend $z_i$ by zero outside $[0,x]$.

Fix $0<b<\lambda B_-$. For $\rho>0$ form the smoothed deletion
\[
 L_\rho(j)=b\int_0^\rho v e^{-vj}\,dv
 \le \min(b/j^2,b\rho^2/2),\qquad D_\rho=\min(K,L_\rho),\quad G=K-D_\rho .
\]
Only a bounded set of distances can be affected by the cap, so
\[
 \ell_\rho=b\int_0^\rho\frac{v}{e^v-1}\,dv+O(\rho^2)
 =b\rho+O(\rho^2),\qquad
 \Delta_\rho=p_K-p_G\ge\theta^2 b\rho-o(\rho)
\]
by Proposition~\ref{prop:loss}. Take $m=2^{-j}N$ with $2^{-j}<x$. For all large records $m\le n$. Put $F(n)=P_K(n)-P_G(n)\ge0$. The identity
\[
 F(n)-F(m)=(n-m)\Delta_\rho-[c_K(n)-c_K(m)]+[c_G(n)-c_G(m)]
\]
also holds for arbitrary deletions with the corresponding pressure loss. The last bracket is nonnegative by \eqref{eq:deficit}. Using $c_K(n)\le c_K(N)$, \eqref{eq:records} and interpolation gives
\begin{align}
 (n-m)\Delta_\rho-c_0j\log2
 &\le F(n)-F(m)\le F(n)\notag\\
 &\le\sum_{1\le a<l\le n} L_\rho(l-a)\,\FK^\fr_{K,[1,n]}(a\conn l).
 \label{eq:energy}
\end{align}
For $\rho=V/N$ with fixed $V>0$ the last expression is
\[
 \frac b2\E\sum_i\int_0^V v
 \left[\iint e^{-v|y-w|}\,d\nu_i^N(y)d\nu_i^N(w)-\frac{|C_i|}{N^2}\right]dv.
\]
The subtracted diagonal is at most $bV^2/(4N)$ in total. The remaining rank tail after $k_0$ is bounded by $\frac{bV^2}{4}\sum_{i>k_0} i^{-2}$, and each term is weakly continuous. Put
\[
 (P_v z)(y)=\frac v2\int_\R e^{-v|y-w|}z(w)\,dw,\qquad
 D(v)=x-\E\sum_i\langle z_i,P_vz_i\rangle_{L^2(\R)} .
\]
The operators are contractions and $\sum_i z_i^2\le1$ on $[0,x]$, so $D(v)\ge0$. Pass to the profile limit in \eqref{eq:energy} with $j,V$ fixed and divide by $b\theta^2$. Then take $j=\lceil\log_2 V\rceil$ for $V>\max(2,1/x)$. The result is
\begin{equation}\label{eq:defect}
 \int_0^V D(v)\,dv\le 2^{-j}V+\frac{c_0j\log2}{b\theta^2}
 \le 1+\frac{c_0}{b\theta^2}\log(2V).
\end{equation}
As $v\to\infty$, $P_v$ is an approximate identity. Dominated convergence, using $\sum_i\|z_i\|_2^2\le x$, gives $D(v)\to x-\E\sum_i\|z_i\|_2^2$. By \eqref{eq:defect} this limit is zero. Hence almost everywhere $\sum_i z_i^2=1$ and $\sum_i z_i\le1$, forcing one entry to be one and the rest zero.

For an indicator $z$ extended by zero,
\[
 \|z\|_2^2-\langle z,P_vz\rangle
 =\frac v4\iint_{\R^2}e^{-v|y-w|}|z(y)-z(w)|\,dy\,dw.
\]
The derivative of the convolution kernel integrates to zero and has absolute value $(v^2/2)e^{-v|y-w|}$. Subtract $z(y)$ under that derivative to obtain
$\E\sum_i\TV(P_v z_i)\le 2vD(v)$.
By \eqref{eq:defect}, $\liminf_{v\to\infty}vD(v)\le c_0/(b\theta^2)$, since any larger eventual lower bound contradicts logarithmic integration. Lower semicontinuity of variation under $L^1$ convergence and Fatou along a realizing sequence give $\E\sum_i\TV(z_i)\le 2c_0/(b\theta^2)$. Each nonnull bounded-support indicator has variation at least two, and finite variation allows only finitely many switches between zero and one, as seen by testing alternating Lebesgue points. This proves the lemma.
\end{proof}

\subsection{One parallel family at a possible interface}
\begin{proposition}\label{prop:interface}
If $\lambda B_-\theta^2>1$, the largest cluster of the free interval $[1,N]$ has limiting density $\theta$ in probability on every fixed finite family of positive-length subintervals of $[0,1]$ in rescaled coordinates, along the records.
\end{proposition}
\begin{proof}
Choose $0<b<\lambda B_-$ with $b\theta^2>1$. In a subsequential profile limit for $n=N$ call $x_0$ an interface of margin $\rho>0$ if the intervals of length $\rho$ immediately to its left and right belong almost everywhere to distinct $S_i$'s. Let $E_\rho$ be existence of such an interface, and $X$ the union of the closed $1/V$-neighborhoods of all of them, where $1/U=\rho/2$ and $V>2U$. To check measurability, observe that for fixed distinct ranks the two interval masses are continuous in the center for atomless measures. The maximal sum of the two masses over admissible centers is measurable by a countable dense set, and equals $2\rho\theta$ exactly when such a center exists. For the event $x\in X$ restrict centers also to $[x-1/V,x+1/V]$, using a dense grid interpolated between the resulting endpoints. Thus
\[
 \E |X|\ge (2/V)\Prb(E_\rho).
\]
Following Pei \cite[Proposition 5.1]{inv} we bound the probability at a fixed position, with a modification needed for the conditional FK law.

Fix $x\in(1/U,1-1/U)$, the only region where $x\in X$ is possible. Set
\[
 W_L=[x-1/U,x-1/V],\qquad W_R=[x+1/V,x+1/U].
\]
If $x\in X$, distinct single ranks fill the two windows. For $\eta>0$ let $F_N$ require at most one \emph{full interval} cluster per window with at least $\eta N$ sites there in rescaled coordinates, and none qualifying in both. Then
\begin{equation}\label{eq:FN}
 \Prb(x\in X)\le\liminf_N\Prb(F_N).
\end{equation}
Indeed realize profile convergence almost surely by the Skorokhod representation. Only ranks up to $1/\eta$ can qualify and masses converge on the two windows by absence of atoms. On $x\in X$, every rank except the unique possible one in each window eventually falls below the threshold there.

Split at $\lfloor xN\rfloor$. Reveal first the edges internal to each half. In the left half let $A$ consist of the vertices in $W_L$ belonging to a left internal cluster with at least $\eta N$ vertices in that window. Define $B$ similarly on the right. Reveal all remaining edges except $A\times B$. Put
\[
 S=\sum_{i\in A,\,j\in B}K_{j-i}.
\]
Opening any selected pair would give a full cluster with at least $\eta N$ sites in each window. Thus on $F_N$ every selected pair is closed. If $A,B$ are nonempty and $F_N$ is still possible, the exposed graph must already connect all of $A$ together and all of $B$ together in two distinct components. Otherwise closing the selected pairs cannot give $F_N$. Thus these remaining bonds form a single parallel family on the contracted graph (Figure~\ref{fig:cut}). Its exact conditional probability of being entirely closed is
\begin{equation}\label{eq:bundle}
 \frac{q}{e^S+q-1}\le q e^{-S}.
\end{equation}
If either set is empty the upper bound is trivial. Hence $\Prb(F_N)\le q\E e^{-S}$. The variable $S$ increases with each internal edge set. Deleting all cross interactions leaves independent free halves and increases the expectation of $e^{-S}$. Applying a separate worst-case opening bound to every pair would lose a factor in the exponent.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small,line cap=round]
\node[anchor=west,font=\bfseries] at (0,3.95) {(a) Expose all but the selected pairs};
\node[anchor=west,font=\bfseries] at (9.35,3.95) {(b) Contract the exposed components};
\fill[deepblue!8] (.45,.86) rectangle (3.25,3.42);
\fill[warm!9] (4.75,.86) rectangle (7.55,3.42);
\draw[black!45] (.08,.85)--(7.92,.85);
\draw[densely dotted] (4,.62)--(4,3.49);
\foreach \u/\lbl in {.45/{x-1/U},3.25/{x-1/V},4.75/{x+1/V},7.55/{x+1/U}}
  {\draw (\u,.77)--(\u,.93); \node[below] at (\u,.73) {$\lbl$};}
\node[above] at (4,3.26) {$x$};
\node[deepblue] at (1.85,3.14) {$A\subset W_L$};
\node[warm] at (6.15,3.14) {$B\subset W_R$};
\foreach \p/\x/\y in {a/1.14/1.43,b/2.03/2.38,c/2.95/1.94,d/5.1/2.24,e/6.78/1.44}
   \coordinate (\p) at (\x,\y);
\foreach \p in {a,b,c}{\foreach \t in {d,e}{\draw[black!50,dashed] (\p)--(\t);}}
\draw[deepblue,very thick] (a) to[bend left=26] (b) to[bend left=31] (c);
\draw[warm,very thick] (d) to[bend left=42] (e);
\foreach \p in {a,b,c}{\fill[deepblue] (\p) circle (2.8pt);}
\foreach \p in {d,e}{\fill[warm] (\p) circle (2.8pt);}
\draw[->,thick] (8.12,2.07)--(9.31,2.07);
\foreach \h in {-1.0,-.6,-.2,.2,.6,1.0}
   \draw[black!55,dashed] (10.12,2.08) .. controls (11.38,{2.08+\h}) and (13.42,{2.08+\h}) .. (14.68,2.08);
\fill[deepblue] (10.12,2.08) circle (4pt);
\fill[warm] (14.68,2.08) circle (4pt);
\node at (12.4,3.21) {Total rate $S$};
\node at (12.4,.71) {$\Prb(\text{all closed}\mid\text{exposed})=\dfrac{q}{e^S+q-1}$};
\draw[deepblue,very thick] (1.52,-.03)--(2.34,-.03);
\node[anchor=west] at (2.44,-.03) {Exposed open paths};
\draw[black!60,dashed] (8.12,-.03)--(8.94,-.03);
\node[anchor=west] at (9.04,-.03) {Pairs still to be sampled};
\end{tikzpicture}
\caption{The conditional cost at a cut. The drawing shows three selected sites on the left and two on the right. If the full-cluster event $F_N$ can still occur, the solid connections must already exist, possibly along paths outside the windows. Opening any of the six dashed pairs then merges the same two components. Their joint closure costs one factor of $q$ in the upper bound.}\label{fig:cut}
\end{figure}

Under the product law take a further subsequence along which both half profiles converge in law, independently of the choice of $\eta$. Lemma~\ref{lem:profile} applies to both, shifting the right half to $[x,1]$. Realize their convergence almost surely. Write $f_\eta^L$ for the indicator of the union of the limiting left pieces $S_i^L$ satisfying $\theta |S_i^L\cap W_L|>\eta$, and $f_\eta^R$ for its counterpart. Every rank satisfying these strict tests qualifies eventually. The windows have positive separation, so $K_{j-i}\ge b/(j-i)^2$ there for large $N$ and the rescaled kernel is bounded continuous on their product. Passing first with just the strictly qualifying ranks gives
\[
 \liminf_N S\ge b\theta^2\iint_{W_L\times W_R}
 \frac{f_\eta^L(y)f_\eta^R(w)}{(w-y)^2}\,dy\,dw .
\]
Use the upper limit of the bounded exponentials in \eqref{eq:FN}--\eqref{eq:bundle}, then let $\eta\downarrow0$. Both indicators increase to one almost everywhere on their windows by the partition property. Consequently
\[
 \Prb(x\in X)\le q\exp\left(-b\theta^2\int_{1/V}^{1/U}\int_{1/V}^{1/U}
                  \frac{dy\,dw}{(y+w)^2}\right)
 \le q(4U/V)^{b\theta^2},
\]
since the integral is $\log((U+V)^2/(4UV))$. Integrate over $x$ and let $V\to\infty$ at fixed $U$. As $b\theta^2>1$, necessarily $\Prb(E_\rho)=0$. Taking a countable sequence of margins tending to zero leaves no interfaces. By Lemma~\ref{lem:profile} a single rank, necessarily the first, fills the interval at density $\theta$. Every subsequential limit is the same, proving the stated convergence.
\end{proof}

\section{A direct comparison with occupied FK blocks}\label{sec:block}
We need to turn a high probability of dense free blocks at one scale into percolation. First we compare independent site dilution with a deterministic change of rates. This extends the normalized Ising comparison of Bhattacharya \cite[Lemma S5.3]{bh} to increasing edge events and all real $q\ge1$.

\begin{lemma}[Independent site dilution]\label{lem:dilution}
Let $D_{ij}$ be nonnegative rates on a finite simple graph, $q\ge1$ and $g>0$ with $g\ge 2\max_i\sum_jD_{ij}$. Write $D(s)_{ij}=s_is_jD_{ij}$ and
\[
 \eta(p)=-g^{-1}\log\big(1-(1-e^{-g})p\big).
\]
For independent Bernoulli variables $\xi_i$ of mean $p$ and every increasing edge event $E$,
\[
 \E_\xi\big[\FK^\fr_{D(\xi)}(E)\big]\ge \FK^\fr_{\eta(p)^2 D}(E).
\]
Each law inside the expectation is normalized separately, with vacant vertices isolated.
\end{lemma}
\begin{proof}
Fix all but one of the $s_j\in[0,1]$ and write $F(s_i)=\FK^\fr_{D(s)}(E)=N/Z$, using the FK weights of Section~\ref{sec:intro}. We have $F'\ge0$. In $Z''$ each term differentiates either one edge weight twice or two distinct weights once each. For positive weights these terms are nonnegative multiples of the weight sums on the events that the differentiated edges are open, since differentiation replaces each such weight by its derivative of the indicated order. In $N''$ the same sums are restricted to $E$. Positive association therefore gives $N''\ge FZ''$. Zero weights follow by continuity or by omitting identically zero terms.

For $s_i>0$ the opening bound gives
\[
 \frac{Z'}Z=\sum_{j:s_jD_{ij}>0}
 \frac{s_jD_{ij}\,\FK^\fr_{D(s)}(ij\text{ open})}{1-e^{-s_is_jD_{ij}}}
 \le\sum_j D_{ij}\le g/2 .
\]
Differentiating $N=FZ$ yields $F''\ge-2(Z'/Z)F'\ge-gF'$. Since $\eta''=g(\eta')^2$, $F\circ\eta$ is convex on $[0,1]$. The map $\eta$ fixes both endpoints. Jensen's inequality applied one coordinate at a time replaces every $\xi_i$ by $\eta(p)$ in the lower bound.
\end{proof}

For the undiluted chain we use the overlapping intervals of Duminil-Copin, Garban and Tassion \cite[Lemma 2 and \S3.2]{dcgt} with the finite core and distance shift of Pei \cite[Proposition 6.1 and Appendix B]{inv}. We include the estimates to track the coefficient of the inverse square.

\begin{lemma}\label{lem:coarse}
For each $a>1$ and real $q\ge1$ there exist $p_*<1$, $D_*<\infty$, $\vartheta>3/4$ and a sequence $M\to\infty$ with the following property. Occupy each of $M$ consecutive sites independently with probability $p\ge p_*$. Given the occupied set, sample the normalized free FK law on it with rate $D_*$ at separation one and $a/(j+1)^2$ at separation $j\ge2$. For its clusters $\mathcal D$,
\[
 \E\left[M^{-2}\sum_{\mathcal D}|\mathcal D|^2\right]\ge \vartheta^2/2.
\]
\end{lemma}
\begin{proof}
Choose $1<a'<a_0<a$ and $3/4<\vartheta<1$ with $\gamma=a'\vartheta^2>1$. First take all sites occupied, with nearest rate $D_0$ to be chosen and rates $a_0/(j+1)^2$ at $j\ge2$. Fix $j_0\ge2$ such that $a_0/(j+1)^2\ge a'/j^2$ for $j\ge j_0$. Let $u(K,\tau)$ be the free probability that on $2K$ sites no cluster has at least $2\tau K$ vertices. We prove that for integers $K\ge j_0$, $C\ge2C_0$ and $\vartheta\le\tau<1$,
\begin{equation}\label{eq:rec}
 u(CK,\tau-C_0/C)\le \tfrac1{100}u(K,\tau)+2C^2u(K,\tau)^2
\end{equation}
with a sufficiently large integer $C_0$ depending only on the fixed parameters.

In $[-CK,CK)\cap\Z$ test the induced internal graph of each
$I_j=[K(j-1),K(j+1))\cap\Z$, $-C+1\le j\le C-1$.
A test is bad if its largest cluster misses the threshold $2\tau K$. Write $u=u(K,\tau)$. Deleting edges outside two disjoint test interiors increases the joint bad probability and gives independence of the interiors. Thus each bad probability is at most $u$ and each disjoint pair costs at most $u^2$. There are fewer than $2C^2$ pairs.

Consecutive good intervals have intersecting large clusters, since each misses fewer than $K/2$ sites in an overlap of size $K$. If all tests are good, count $C$ disjoint ones in the connected chain. Otherwise, excluding disjoint bad pairs leaves one bad index $i$ or two consecutive bad indices $i,i+1$, with $i$ the smallest. The good chains of indices $j\le i-2$ and $j\ge i+2$ give connected sets of sizes at least $\tau K(C+i-2)$ and $\tau K(C-i-2)$ by counting alternate intervals (use zero for an empty chain). Their combined size suffices for $2CK(\tau-C_0/C)$. If $D=C-|i|<C_0/4$, the larger alone suffices.

For $D\ge C_0/4$ all pairs between these two sets have distance greater than $2K$, so none enters any test. Reveal the test interiors first, and then all remaining edges except these pairs. Their conditional probability of staying closed is at most $qe^{-S}$ by \eqref{eq:bundle}, with $S$ their total rate. If already connected, closure has probability $e^{-S}$. For $R=\lfloor KD/4\rfloor$ and $m\le R$, the $m$-th closest point of either set to $Ki$ is within $3K+m/\tau$. Indeed use $\lceil m/(2\tau K)\rceil$ disjoint intervals starting at index $i\pm2$ and stepping out by two. They fit since $2\lceil m/(2\tau K)\rceil\le D/(4\tau)+2\le D-1$ for large $C_0$. Thus
\[
 S\ge a'\tau^2 \sum_{m,n=1}^{R}(6K+m+n)^{-2}\ge\gamma\log(D/128).
\]
For the last inequality integrate on $[1,R+1]^2$. The integral is $\log((A+R)^2/(A(A+2R)))$ with $A=6K+2$, and its ratio inside the logarithm is at least $R/(2A)\ge D/128$ for large $D$.

The event specifying the smallest bad index and excluding disjoint bad pairs is decided by the tests and has probability at most $u$. There are at most two indices for each $D$. Hence failures in this central case cost at most
$2qu\sum_{D\ge C_0/4}(128/D)^\gamma\le u/100$ for $C_0$ large. This proves \eqref{eq:rec}.

Take $C_n=n^3 C_1$, $K_1=C_1$, $K_{n+1}=C_{n+1}K_n$, and $\tau_{n+1}=\tau_n-C_0/C_{n+1}$ starting at $\vartheta<\tau_1<1$. Choose $C_1$ large enough that $\tau_n\ge\vartheta$ and all scale conditions hold. Requiring every consecutive bond to be open gives $u(K_1,\tau_1)\le 2C_1q e^{-D_0}$. Fix $D_0$ so this is at most $10^{-5}C_1^{-2}$. For $w_n=C_n^2u(K_n,\tau_n)$, \eqref{eq:rec} and $C_{n+1}/C_n\le8$ give
$w_{n+1}\le0.64w_n+8192w_n^2$.
Thus $w_n\le10^{-5}$ by induction. On $M=2K_n$ sites a cluster of size at least $\vartheta M$ occurs with probability above $1/2$.

Now fix $D_*=2D_0$ and use Lemma~\ref{lem:dilution} with $g=4(D_*+\sum_{j\ge2}a/(j+1)^2)$, uniformly in $M$. Choose $p_*<1$ so close to one that $\eta(p_*)^2\ge\max(1/2,a_0/a)$. The resulting deterministic rates dominate those just used. The large-cluster event is increasing and its threshold exceeds one, so isolated vacant sites do not affect it. Its probability after dilution is still above $1/2$, giving the asserted second moment.
\end{proof}

\subsection{Comparing fixed physical pairs}
We spell out how to use the lemma without requiring a monotone choice of a large cluster. We adapt Bhattacharya's fixed-pair argument \cite[Lemmas S5.2--S5.3]{bh}. Divide $ML$ physical sites into $M$ consecutive blocks of length $L$, using the same rule on the internal edges of each block to declare it occupied. In an occupied block $i$ select a connected set $C_i$ of size at least $\theta' L$ by a fixed internal rule. In a vacant block put $C_i=\varnothing$.

Suppose the probability of occupation in one free block is at least $p_*$ and, for every choice made by the rule, the total rate between any two selected nonempty sets is at least the corresponding rate of Lemma~\ref{lem:coarse}. Then
\begin{equation}\label{eq:physical}
 \E^\fr_{K,[1,ML]}\left[(ML)^{-2}\sum_C |C|^2\right]\ge
 (\theta')^2\vartheta^2/2
\end{equation}
along the sequence from the lemma. Indeed, for fixed physical $x,y$ the conditional probability of their connection given all internal edges increases with those edges because the conditional cross-edge law gains wiring and the connection event itself is increasing. The internal marginal dominates independent free interiors by deletion. Replace it by this product \emph{before} selecting any sets to bound the expectation of that conditional probability from below. The occupancies now are independent with a common probability $p\ge p_*$. The conditional cross-edge law is still the original one for each fixed interior configuration.

Given the internal configurations, retain only edges between selected sets, contracting each set. The conditional law on retained edges after deleting the other cross rates is free FK on the occupied blocks with the summed rates. Distinct selected sets are in different blocks before the cross edges are added. By comparison the conditional probability for $x\in C_i,y\in C_j$ is at least the connection probability of $i,j$ in the normalized chain given the same occupations. For $i=j$ use one. Summing these fixed-pair inequalities, using $|C_i|\ge\theta'L$ on occupied blocks and then averaging over occupations, gives \eqref{eq:physical}.

For every $T>0$ the left side of \eqref{eq:physical} is at most
\begin{equation}\label{eq:upperphysical}
 \frac{T}{ML}+\FK_K^\fr(|C_0|\ge T)
\end{equation}
by separating clusters of size below $T$ and using infinite-volume domination for the others. Let $M\to\infty$ along the sequence and then $T\to\infty$. Thus the block conditions imply percolation in the free law.

\subsection{Facing layers}
Suppose $K_j=\lambda J_j$, $J_j\ge B'/j^2$ for $j\ge n_0$ and $\lambda B'(\theta')^2\ge a>1$. Choose an integer $m\ge16D_*/a$ and a dyadic $L$ divisible by $2^m$ with $L\ge2^{m-1}n_0$. Following \cite[(S5.8)--(S5.15)]{bh} and \cite[\S6]{inv}, define for $0\le k<m$
\[
 l_k=L2^{-k},\qquad E_k=(l_k/2,l_k]\cap\Z,\qquad E_k^*=\{L+1-j:j\in E_k\}.
\]
Occupy a block if one internal cluster has size at least $\theta'L$ and at least $\theta' l_k/2$ vertices in each $E_k$ and $E_k^*$. Select one such cluster. For block separation $j\ge2$, all pair distances lie between $L$ and $(j+1)L$, giving total rate at least $a/(j+1)^2$. For adjacent blocks pair the left block's $E_k^*$ with the right block's $E_k$. Distances are in $[l_k,2l_k]$, so each layer contributes at least
\[
 \frac{\lambda B'(\theta'l_k/2)^2}{(2l_k)^2}\ge a/16.
\]
These pair sets are disjoint across $k$, giving at least $D_*$ as required.

\section{The two tail regimes}\label{sec:finish}
For both Theorems~\ref{thm:jump} and~\ref{thm:heavy}, $J_j\ge B'/j^2$ eventually for some $B'>0$. Hence the support is infinite and connected. Theorem~\ref{thm:lattice} applies at all positive strengths. For small $\lambda$ the independent upper bound and a sum over simple paths exclude percolation when $2\lambda\sum_j J_j<1$. For finiteness of $\lambda_c$ take $a=2$ and $\theta'=1/2$ in the preceding construction. Fix all coarse constants and then a sufficiently large dyadic $L\ge2n_0$. The graph on the block with every distance at least $n_0$ present is connected, as every point is linked to at least one endpoint and the endpoints are linked. These finitely many edges are simultaneously open with probability tending to one as $\lambda\to\infty$. Thus for large $\lambda$ both the occupation and rate requirements hold. Equations \eqref{eq:physical}--\eqref{eq:upperphysical} give $0<\lambda_c<\infty$.

\begin{proof}[Proof of Theorem~\ref{thm:jump}]
Pei \cite[Corollary 1.2]{gap} gives $\lambda_c C_-\theta_c^2\ge1$. Suppose $\lambda_c B_-\theta_c^2>1$. Choose $0<B'<B_-$, $0<\theta'<\theta_c$ and $1<a<\lambda_c B'(\theta')^2$. Fix the constants of Lemma~\ref{lem:coarse}, $n_0$ and the layer count $m$ first. By Proposition~\ref{prop:interface} applied at criticality to the whole block and these finitely many layers, the occupation probability tends to one along the dyadic records. Fix a large such $L$ with probability strictly above $p_*$. The free block law is continuous in $\lambda$. Hence for some $\lambda<\lambda_c$ both the occupation probability and $\lambda B'(\theta')^2$ still exceed their respective thresholds. The block comparison proves percolation there, a contradiction. This gives \eqref{eq:sandwich}. If $j^2J_j\to B$, the part $\sum_{j\le N}jJ_j$ is $B\log N+o(\log N)$ and $N\sum_{j>N}J_j=O(1)$. Thus $B_-=C_-=B$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:heavy}]
We detail the implication of Pei's two-scale argument \cite[Propositions 4.1 and 5.1, \S7]{heavy} using Proposition~\ref{prop:loss}. Suppose $K=\lambda J$ has density $\theta>0$ at $\lambda>0$. We will obtain percolation at a smaller strength. Fix $\epsilon$ for which the lower limit in \eqref{eq:heavy} is below $\theta^2/16$, and abbreviate $b_N=b_N^\epsilon$. For every $A>0$, all but finitely many $j\le N$ have $J_j\ge A/j^2\ge A/N^2$, so $N^2 b_N\to\infty$. There are infinitely many dyadic lengths $N$ with
\[
 c_K(N)-c_K(N/2)\le(\theta^2/8)\lambda\epsilon N^2 b_N .
\]
Otherwise summation over dyadic lengths, using $c_K(N)\le\lambda\mass_J(N)$ and divergence of the denominator in \eqref{eq:heavy}, would force the lower limit to be at least $\theta^2/8$.

At such $N$ delete rate $\lambda b_N$ at each distance $j\le N$ with $J_j\ge b_N$. The mass $\ell$ lies between $\lambda\epsilon N b_N$ and $\lambda N b_N$. It tends to zero since $(\epsilon N/2)b_N\le\sum_{j>\epsilon N/2}J_j$. Write $G$ for the depleted interaction and $F(n)=P_K(n)-P_G(n)$, using the same $G$ at both scales. For large selected $N$, \eqref{eq:loss} gives $p_K-p_G\ge(3/4)\theta^2\ell$. The deficit comparison and interpolation then give
\[
 \frac{\theta^2}{4}\lambda\epsilon N^2 b_N
 \le F(N)-F(N/2)\le F(N)
 \le \frac{\lambda b_N}{2}\E^\fr_{K,[1,N]}\sum_C|C|^2 .
\]
The largest cluster fraction $X$ satisfies $\sum_C|C|^2\le N^2 X$. Thus $\E X\ge2\eta$ with $\eta=\theta^2\epsilon/4$. Since $X\le1$, $\Prb(X\ge\eta)\ge\eta$.

To use the block comparison take $a=2$ and fix $p_*,D_*$ from Lemma~\ref{lem:coarse}. Choose $r_0$ with $1-(1-\eta)^{r_0}>p_*$ and put $\theta'=\eta/r_0$. Choose $A$ so large that $(\lambda/2)A(\theta')^2>\max(2,8D_*)$. By the first hypothesis of \eqref{eq:heavy}, $J_j\ge A/j^2$ for $j\ge n_0$ with some $n_0$. Fix one of the selected $N$ so large that $L=r_0N\ge2n_0/\theta'$.

In a free block of length $L$ test its $r_0$ disjoint cells of length $N$ for a cluster of size $\eta N$ or larger using only edges within the cell. Occupy the block on at least one success. Deleting intercell edges shows the probability of occupation exceeds $p_*$. By continuity it still does so for some $\lambda'\in(\lambda/2,\lambda)$. Select a successful cell cluster in each occupied block. For separation $j\ge2$ the total cross rate is at least $2/(j+1)^2$. For adjacent blocks omit the last $n_0$ sites of the left block, leaving at least $\theta'L/2$ selected sites there. Pair them with the selected sites of the right block. Distances lie between $n_0$ and $2L$, giving rate at least $\lambda' A(\theta')^2/8>D_*$. The fixed-pair argument \eqref{eq:physical}--\eqref{eq:upperphysical} now gives free percolation at $\lambda'<\lambda$. In particular $\theta(\lambda_c)=0$, and right continuity from Section~\ref{sec:lattice} proves continuity at criticality.
\end{proof}

\paragraph{Scope.}
For $q>2$ the radial comparison already fails on one edge. The block lemma alone gives no pressure estimate in that range. For $1<q<2$ the argument leaves open the critical behavior for heavier tails without the proportion hypothesis and the sharp value for unequal coefficients in \eqref{eq:sandwich}.

\appendix
\section{The density of a stationary ergodic bond law}\label{sec:cap}
The criterion of Aizenman and Newman \cite[Proposition 4.1]{an} uses the strong FKG property and a supremum of escape probabilities over exterior conditions. See also \cite[Theorems 3.1--3.2 and Lemma 3.1]{accn} for its application to the wired state. We give a bound in terms of the density of the sampled law itself, without assuming positive association. The argument uses the bridge test and covering interpretation of Pei \cite[\S3 and Remark 5.1]{gap}. We first fix the short edges, so that only the long edges need comparison with a product law.

\begin{proposition}\label{prop:cap}
Let $\mu$ be a stationary ergodic law on bonds of $\Z$. Suppose that for each pair $x,y$ at distance $n\ge1$,
\[
 \mu(xy\text{ open}\mid\text{all other bonds})\le 1-e^{-K_n}
 \quad\text{almost surely},\qquad
 0\le K_n<\infty,\qquad B_+=\limsup_{n\to\infty}n^2K_n<\infty .
\]
If $f=\mu(0\conn\infty)>0$, then $B_+ f^2\ge1$.
\end{proposition}

In particular the conclusion holds for the free FK law at every $q\ge1$, by the conditional bounds and mixing in Section~\ref{sec:lattice}. It requires no identification with the wired law. For the wired FK density Pei's bound \cite[Theorem 1.1]{gap} uses $\liminf_N\mass_K(N)/\log N\le B_+$ and also applies when $B_+=\infty$.

\begin{proof}
Suppose $B_+f^2<1$. Fix $\rho>f$, $B'>B_+$ and $a<1$ with $B'\rho^2<a$. Choose $L$ so that $\mu(0\conn\Z\setminus[-L,L])<\rho$, possible by continuity from above. Write $p_n=1-e^{-K_n}$. Choose an integer $R>2L$ so large that $K_n\le B'/n^2$ and $p_n<1/2$ for $n>R$, and
\[
 \varepsilon=4(2L+1)\sum_{n>R}p_n,\qquad B'(\rho^2+\varepsilon)<a .
\]

\paragraph{The short edges.}
Reveal all bonds of length at most $R$. Call a vertex $x$ active if it is joined by these edges to the exterior of $x+[-L,L]$. The active sites have density strictly below $\rho$ almost surely by ergodicity. Index the gap between $i$ and $i+1$ by $i$. The probability that no open short edge crosses a given gap is at least $\exp(-\sum_{n\le R}nK_n)>0$ by successive conditioning. Call such a gap good if, for every $m\ge m_0$, the $m$ sites immediately to either side contain at most $\rho m$ active sites on each side. The two one-sided ergodic averages at a fixed gap converge almost surely. Thus for some fixed $m_0$ a gap is good with probability $\gamma>0$, and good gaps have density $\gamma$ in both directions.

The conditional opening bound passes to every partial history off the tested edge by the tower property. Given the short edges, reveal the long edges in a countable order using common uniform variables to couple them below independent bonds with probabilities $p_n$. Write $\Prb$ for this product law with the short configuration fixed. Constants $c,C>0$ may change from line to line and are uniform over short configurations, good gaps and $N$.

\paragraph{A single gap.}
Fix $N>R$. For a good gap $i$ test all edges $e=xy$ crossing it with $R<y-x\le N$, $x\le i<y$. An endpoint qualifies for $e$ if it is active or if a different open edge of length in $(R,N]$ has an endpoint within distance $L$ of it. Let $F_e$ be the event that $e$ is open and both endpoints qualify. Set $D_i=\bigcap_e F_e^c$ over the tested edges. Since a witness distinct from $e$ is independent of $e$,
\[
 \Prb(F_e)\le p_{y-x}\big(\ind_{\{x,y\ {\rm active}\}}+\varepsilon\big).
\]
The error bounds the sum over the two endpoint neighborhoods and both directions of a witness.

For integers $1\le u\le N$ we claim
\begin{equation}\label{eq:gapcost}
 \sum_{\substack{e\ {\rm tested\ at}\ i\\ |e|\ge u}}
 -\log(1-\Prb(F_e))\le a\log(N/u)+C ,
\end{equation}
where $|e|$ is edge length. Indeed, write $j=i+1-x$, $k=y-i$, so $|e|=j+k-1$. Majorize the truncated inverse square by
\[
 \frac{\ind_{\{j,k\le N\}}}{\max(u,j+k-1)^2},\qquad j,k\ge1 .
\]
This decreases in each coordinate. The first $m$ positions on either side contain at most $\rho m+m_0$ active sites. By summation by parts, against any decreasing nonnegative test their counting measure is bounded by $\rho$ times counting measure plus $m_0$ units at $1$. Apply this twice. Terms using an atom at $1$ are bounded by a constant, while the full double sum is at most
$\sum_{n=1}^{2N}n/\max(u,n)^2\le\log(N/u)+O(1)$.
Thus the sum of $\Prb(F_e)$ has logarithmic coefficient at most $B'(\rho^2+\varepsilon)$. Passing to negative logarithms costs $O(\sum_{n>R}n p_n^2)=O(1)$. This proves \eqref{eq:gapcost}. Positive association of the decreasing avoidances in the product law gives
\begin{equation}\label{eq:gapone}
 \Prb(D_i)\ge c N^{-a}.
\end{equation}

\paragraph{Two gaps.}
For good gaps $i,j$ at distance $1\le d\le N$ we claim
\begin{equation}\label{eq:gaptwo}
 \Prb(D_i\cap D_j)\le C(N/d)^a\Prb(D_i)\Prb(D_j).
\end{equation}
For $d\le24(L+1)$ this follows from \eqref{eq:gapone}. Otherwise put $z=j+1/2$ and $W=\Z\cap[z-d/3,z+d/3]$. In $D_i$ drop every test whose edge has an endpoint within $L$ of $W$, obtaining $A$. This also removes all dependence on witnesses wholly inside $W$. Each dropped edge has length at least $d/2$, and one endpoint in an interval of $O(d)$ sites. Closing them costs total rate $O(d\sum_{n\ge d/2}K_n)=O(1)$. By positive association with $A$,
$\Prb(D_i)\ge c\Prb(A)$.

In $D_j$ keep only tests of length $<d/8$ and allow only witnesses with both endpoints in $W$, obtaining $E$. These tested edges lie in $W$, so $E$ and $A$ are independent. To recover $D_j$ from $E$ we impose two further decreasing events.
\begin{itemize}
\item Close all long edges from within $d/8+L$ of $z$ to outside $W$. This excludes every omitted witness for the retained tests. Each such edge has length at least $d/8$, so their total rate is $O(1)$.
\item Impose the original avoidances for tests of length at least $d/8$. By \eqref{eq:gapcost} with $u=\lceil d/8\rceil$ and positive association, their joint probability is at least $c(d/N)^a$.
\end{itemize}
Hence $\Prb(D_j)\ge c(d/N)^a\Prb(E)$. Since $D_i\cap D_j\subset A\cap E$, independence gives \eqref{eq:gaptwo}.

\paragraph{Blocking escape.}
In a window of $N$ gaps let $I$ be its good gaps and put $Y=\sum_{i\in I}\ind_{D_i}/\Prb(D_i)$. By \eqref{eq:gapone}--\eqref{eq:gaptwo},
\[
 \E Y=|I|,\qquad
 \E Y^2\le C N^{1+a}+C N\sum_{d=1}^{N}(N/d)^a=O(N^2)
\]
since $a<1$. If $|I|\ge\gamma N/2$, Cauchy--Schwarz gives $\Prb(Y>0)\ge c>0$. Almost surely for all large $N$ both windows $[-3N,-2N)$ and $[2N,3N)$ meet this count by the ergodic theorem. The event $Y>0$ in each window is decreasing in the long edges. Also, closing every edge of length greater than $N$ incident to $[-5N,5N]$ costs total rate at most $2(10N+1)\sum_{n>N}K_n=O(1)$. By positive association all three events hold together with probability bounded below.

They prevent any open path from $[-\lfloor N/2\rfloor,\lfloor N/2\rfloor]$ to the exterior of $[-5N,5N]$. Indeed, stop a simple such path on first exit, say to the right. All its edges have length at most $N$. At the selected right gap it crosses from left to right by a long edge $e$, since the gap is good. Both endpoints of $e$ lie in $[N,4N]$, farther than $L$ from both ends of the path for large $N$. Follow the path away from $e$ in each direction. Either short edges leave the corresponding $L$-neighborhood or a different long edge starts within it. Thus both endpoints qualify, contradicting $D_i$ at that gap. For a left exit the crossing endpoints lie in $[-4N,-N]$ and the same argument applies.

Conditional domination transfers this lower bound on nonconnection to $\mu$ whenever both windows meet the count. After averaging, its lower limit is positive. But $f>0$ and ergodicity imply that the growing inner interval meets an infinite cluster with probability tending to one. This contradiction proves the proposition.
\end{proof}

\section*{Contributions}
Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.3 and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\setlength{\bibsep}{2pt plus 0.3pt}

\end{document}